\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Super-Exponential Lower Bound for Schur Numbers},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\Sm}{S_{\mathrm{mod}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\numberthis}{\stepcounter{equation}\tag{\theequation}}
\title{A Super-Exponential Lower Bound for Schur Numbers}
\author{Samuel Korsky}
\date{December 26, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove that the Schur numbers satisfy $S(k)\ge 2^{(1/2-o(1))k\sqrt{\log_2 k}}$. In particular, $S(k)^{1/k}\to\infty$, answering a question of Abbott and Moser. The same bound holds for modular Schur numbers.
\end{abstract}

\section{Introduction}
\label{sec:intro}

For a positive integer $n$, write $[n]=\{1,\ldots,n\}$. A set $A$ is \emph{sum-free} if there are no $x,y,z\in A$ with $x+y=z$. The summands $x$ and $y$ need not be distinct. The Schur number $S(k)$ is the largest $n$ for which $[n]$ can be partitioned into at most $k$ sum-free sets. All logarithms are in base two.

\begin{theorem}\label{thm:schur}
As $k\to\infty$,
\[
S(k)\ge 2^{(1/2-o(1))k\sqrt{\log k}}.
\]
\end{theorem}

In 1966, Abbott and Moser~\cite[p.~395]{abbottmoser} proved that $\lim_{k\to\infty}S(k)^{1/k}$ exists, leaving open whether it is finite or infinite. Theorem~\ref{thm:schur} shows that the limit is infinite.

Schur~\cite{schur} introduced the problem to give a short proof of a theorem of Dickson. For each positive integer $d$, the congruence $x^d+y^d\equiv z^d\pmod p$ has a solution with $xyz\not\equiv0\pmod p$ for every sufficiently large prime $p$. Indeed, colour $[p-1]$ by the cosets of the subgroup of $d$th powers in $\F_p^\times$. There are at most $d$ cosets. If $p-1>S(d)$, dividing a monochromatic sum by a representative of its coset gives the required solution.

Schur proved that for every $k\ge1$,
\[
\frac{3^k-1}{2}\le S(k)<e\,k!.
\]
For the lower bound, he replaced each $a$ in a sum-free partition of $[n]$ by $3a-1$ and $3a$ in its old colour, and gave $1,4,\ldots,3n+1$ a new colour. This gives $S(k+1)\ge3S(k)+1$. In a footnote on the last page of his paper, Schur observed that his lower bound is exact only for $k\le3$.

The first five Schur numbers are $1,4,13,44,160$. Baumert obtained $S(4)=44$ by computer search~\cite{golomb}. In 1994, Exoo~\cite{exoo} gave a partition of $[160]$ into five sum-free sets. In 2018, Heule~\cite{heule} used a SAT solver to prove that no such partition of $[161]$ exists.

Small examples give asymptotic bounds. Abbott and Moser~\cite{abbottmoser} used $S(4)=44$ to show that $\lim_{k\to\infty}S(k)^{1/k}\ge89^{1/4}$. Abbott and Hanson~\cite[Corollary~2.1]{abbotthanson} later proved the product inequality
\[
2S(a+b)+1\ge (2S(a)+1)(2S(b)+1).
\]
Taking $b=1$ recovers Schur's recurrence, and taking $b=4$ gives $S(k)\gg 89^{k/4}$.

Rowley~\cite{rowley} generalised this construction using templates. A template prescribes colours for some residue classes and uses a smaller colouring to fill the remaining positions. Ageron, Casteras, Pellerin, Portella, Rimmel and Tomasik~\cite{ageron} obtained $S(k+5)\ge380S(k)+148$. More recently, Masbatin~\cite{masbatin} obtained $S(k+7)\ge4095S(k)+1750$, raising the lower bound on the limit to $4095^{1/7}=3.2812\ldots$.

Let $R_k(3)$ be the least $n$ for which every $k$-colouring of the edges of $K_n$ contains a monochromatic triangle. Given a sum-free colouring of $[n]$, colour the edge $ij$ on $\{0,\ldots,n\}$ by the colour of $|i-j|$. The two successive gaps between three vertices sum to the third gap. Hence, as observed by Abbott and Moser~\cite[p.~396]{abbottmoser},
\[
S(k)+2\le R_k(3).
\numberthis\label{eq:ramsey}
\]
In a colouring with no monochromatic triangle, the neighbours of any vertex joined to it in a given colour span no edge of that colour. This gives the recurrence $R_k(3)\le k(R_{k-1}(3)-1)+2$ of Greenwood and Gleason~\cite{greenwood}. Starting with Tatarevic's bound $R_4(3)\le60$~\cite{tatarevic}, this yields
\[
\frac{S(k)+1}{k!}\le\frac{R_k(3)-1}{k!}\le\frac{59}{24}+\sum_{j=5}^k\frac1{j!}<e-\frac14\qquad(k\ge4).
\]

OpenAI~\cite[Chapter~9]{openai} recently proved that $R_k(3)\ge k^{(1/3-o(1))k}$. The construction in~\eqref{eq:ramsey} can be reversed if all edges of a given length have the same colour, by considering the triangle on $0,x,x+y$. The Ramsey bound alone gives no such guarantee. It remains open whether $S(k)\ge k^{ck}$ for some absolute $c>0$ and all sufficiently large $k$.

Our construction begins in a binary vector space. Let $\chi_2(n)$ be the least number of sum-free sets into which $\F_2^n\setminus\{0\}$ can be partitioned. The points of the binary projective space $\PG(n-1,2)$ are the nonzero vectors of $\F_2^n$, and its lines are the triples $\{x,y,x+y\}$ with $x,y$ distinct and nonzero. Thus $\chi_2(n)$ is the minimum number of colours needed to avoid a monochromatic line.

Bishnoi, Cames van Batenburg and Ravi~\cite{bishnoi} showed that
\[
(1-o(1))\frac n{\log n}\le\chi_2(n)\le\lfloor 2n/3\rfloor+1
\]
and asked in Section~6.1 of their paper whether $\chi_2(n)$ grows linearly or is $o(n)$. For the lower bound, colouring the edge $xy$ on $\F_2^n$ by the colour of $x+y$ gives $2^n<R_{\chi_2(n)}(3)$. We improve the upper bound.

\begin{theorem}\label{thm:binary}
As $n\to\infty$,
\[
\chi_2(n)\le (2+o(1))\frac n{\sqrt{\log n}}.
\]
\end{theorem}

We deduce Theorem~\ref{thm:schur} from Theorem~\ref{thm:binary} in Section~\ref{sec:integers}. Given a sum-free colouring in dimension $m$ with $t$ colours, we can cover $[2^{hm}]$ by $m+ht$ sum-free sets for every positive integer $h$. Thus it suffices to make the ratio $m/t$ large. We do this in Sections~\ref{sec:step} and~\ref{sec:iterate}.

\section{From binary vectors to integers}
\label{sec:integers}

Let $\Sm(k)$ be the largest $n$ for which $[n]$ admits a $k$-colouring with no monochromatic solution to $x+y\equiv z\pmod{n+1}$. Clearly $\Sm(k)\le S(k)$. Abbott and Wang~\cite[Problem~I]{abbottwang} conjectured equality for all $k$. This is known for $k\le5$, as noted by Sanders~\cite{sanders}.

We prove Theorem~\ref{thm:schur} for $\Sm(k)$ by a variant of the digit argument of Abbott and Moser~\cite[pp.~394--395]{abbottmoser}. With one colour per position we set aside the residues which could cause a carry. On the remaining residues, any sum holds digit by digit.

\begin{lemma}\label{lem:transfer}
If $\chi_2(m)\le t$, then for every positive integer $h$,
\[
\Sm(m+ht)\ge (3\cdot2^h-1)^m-1\ge2^{hm}.
\]
\end{lemma}

\begin{proof}
Put $B=2^h$ and $D=3B-1$. Write each nonzero residue modulo $D^m$ in the form
\[
d_0+d_1D+\cdots+d_{m-1}D^{m-1}\pmod{D^m},\qquad -B<d_i<2B.
\]
The allowed digits form a complete system of residues modulo $D$, so we can determine them successively, starting with $d_0$. They cannot all be zero.

If any digit is at least $B$, use the least $i$ with $d_i\ge B$ as the colour. Otherwise let $2^j$ be the largest power of two dividing every digit. Since $0<\max_i|d_i|<2^h$, we have $0\le j<h$. Use $j$ together with the colour of the nonzero vector
\[
\left(\frac{d_0}{2^j},\ldots,\frac{d_{m-1}}{2^j}\right)\pmod2
\]
in a fixed sum-free $t$-colouring of $\F_2^m\setminus\{0\}$. The two rules use disjoint sets of $m$ and $ht$ colours. For instance, when $m=h=t=1$ we obtain the two classes $\{2,3\}$ and $\{1,4\}$ modulo five.

Suppose $x+y\equiv z\pmod{D^m}$ is monochromatic. Write $a_i,b_i,c_i$ for the respective digits. If $a_j+b_j=c_j$ for all $j<i$, then subtracting the first $i$ digits and dividing by $D^i$ gives
\[
a_i+b_i\equiv c_i\pmod D.
\]
If $|a_i|,|b_i|,|c_i|<B$, we have $|a_i+b_i-c_i|\le3(B-1)<D$, so $a_i+b_i=c_i$ in the integers.

If the colour is a position $i$, equality holds at all earlier positions. Thus $D$ divides $a_i+b_i-c_i$. But all three digits now lie in $[B,2B-1]$, so $1\le a_i+b_i-c_i\le3B-2<D$.

Otherwise $a_i+b_i=c_i$ for every $i$. Dividing all three digit vectors by the common $2^j$ and reducing modulo two gives a monochromatic sum in $\F_2^m\setminus\{0\}$, also impossible. This proves the first inequality. The second follows from $D>2^h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:schur} assuming Theorem~\ref{thm:binary}]
For large $k$, put $m=\lfloor k/\log k\rfloor$, $t=\chi_2(m)$ and $h=\lfloor(k-m)/t\rfloor$. Colouring by the first nonzero coordinate gives $t\le m$. Thus $ht\ge k-m-t=(1-o(1))k$. Since $\log m\sim\log k$, Lemma~\ref{lem:transfer} and Theorem~\ref{thm:binary} give
\[
\frac{\log S(k)}k\ge\frac{\log\Sm(k)}k\ge\frac{ht}k\cdot\frac m t\ge(1/2-o(1))\sqrt{\log k}.\qedhere
\]
\end{proof}

\section{The binary construction}
\label{sec:step}

Given a sum-free $k$-colouring of $\F_2^m\setminus\{0\}$, we can colour a nonzero vector of length $2Mm$ by the position and colour of its first nonzero block of length $m$. This takes $2Mk$ colours, leaving the number of dimensions per colour unchanged.

Arrange the blocks in two rows of length $M$. At each position we add one bit for each of the first $g$ colours, gaining $Mg$ dimensions. We shall need very few extra colours to do this. The key hypothesis is that for each of the first $g$ colours there is a small set of coordinates on which every vector of that colour has at least one $1$. The construction increases the size of each such set by just one.

\begin{lemma}\label{lem:step}
Let $1\le g\le k$ and $1\le r\le m$. Suppose that $f:\F_2^m\setminus\{0\}\to[k]$ is a sum-free colouring. Suppose that for each $a\in[g]$ there is a projection $\pi_a$ onto $r$ coordinates such that
\[
f(v)=a\quad\Longrightarrow\quad \pi_a(v)\ne0.
\numberthis\label{eq:projection}
\]
For any integer $s\ge0$, put $L=2^{r+s}$ and $M=L^2$. There is a colouring with the same properties for the parameters
\[
m'=M(2m+g),\qquad k'=2Mk+2^{-s}Mg,\qquad g'=2Mg,\qquad r'=r+1.
\]
\end{lemma}

\begin{proof}
Index the positions by the points of the affine plane $P=\F_L^2$, in any fixed order. Assign a distinct slope $d_w\in\F_L$ to each nonzero $w\in\F_2^r$. We call the lines $t=d_w v+c$ in coordinates $(v,t)$ the lines of direction $w$. We use only these lines. There are at most $2^rL=2^{-s}M$ of them, and any two distinct points on a line determine its direction.

Write a vector of the new space as $(u,x,y)$, where
\[
u,x\in(\F_2^m)^P,\qquad y\in\F_2^{P\times[g]}.
\]
Order the indices $i=(p,a)\in P\times[k]$ lexicographically, comparing the points first. For convenience put $y_i=0$ and $\pi_a=0$ when $a>g$. We allow unused colours. The colours are
\[
U_i,\ X_i\quad(i\in P\times[k]),\qquad E_{\ell,a}\quad(\ell\text{ a line},\ a\in[g]).
\]
We also write $U_{p,a}$ and $X_{p,a}$ for $U_i$ and $X_i$. The rows account for $2Mk$ colours and the lines for at most $2^{-s}Mg$ more.

If $u=0$ and $x\ne0$, take the first $q$ with $x_q\ne0$ and use $X_{q,f(x_q)}$. If $u=x=0$, use $U_i$ for the \emph{last} index $i$ with $y_i=1$.

Now suppose $u\ne0$. Let $p$ be the \emph{first} point with $u_p\ne0$, put $a=f(u_p)$ and write $i=(p,a)$. We would like to use $U_i$. The difficulty is that two vectors with the same $u,x$ can sum to a vector $(0,0,y')$ whose last nonzero bit is $i$. To prevent this, we shall ensure that whenever we use $U_i$ for fixed $u,x$, the bit $y_i$ is determined by the later bits.

We shall reuse some of the colours $X_j$. So far, for $j=(q,b)$ with $b\le g$, every vector of colour $X_j$ has $f(x_q)=b$ and hence $\pi_b(x_q)\ne0$. In particular, two vectors with $\pi_b(x_q)=0$ cannot sum to any of these vectors.

\begin{samepage}
First look for an index $j=(q,b)$ satisfying
\[
j\le i,\qquad \pi_b(x_q)=0,\qquad y_j=1.
\numberthis\label{eq:first}
\]
If there is such an index, use $X_j$ for the first one. We call this an \emph{early} use of $X_j$.
\par\end{samepage}

If no such index exists and $\pi_a(x_p)=0$, use $U_i$. In this case $y_i=0$ by~\eqref{eq:first}.

In the remaining case $w=\pi_a(x_p)\ne0$, so $a\le g$ and $x_p\ne0$. On the line $\ell$ of direction $w$ through $p$, take the last $q$ with $x_q\ne0$. Thus $q\ge p$. If $q=p$, use $E_{\ell,a}$. If $q>p$, put $j=(q,f(x_q))$ and use
\[
U_i\quad\text{if }y_i=y_j,\qquad X_j\quad\text{if }y_i\ne y_j.
\]
When $q>p$, the points $p$ and $q$ determine $w$, so we need not record it in the colour $X_j$.

We check~\eqref{eq:projection} for the new colouring. For each $i=(p,a)$ with $a\le g$, use the projections
\[
(\pi_a(u_p),y_i)\quad\text{for }U_i,\qquad (\pi_a(x_p),y_i)\quad\text{for }X_i.
\]
By~\eqref{eq:projection} the first component is nonzero except when $U_i$ is used with $u=0$ or $X_i$ is used early. In both cases $y_i=1$. This gives projections onto $r+1$ coordinates for $2Mg$ colours, which we number first.

In characteristic two, $v_1+v_2=v_3$ is equivalent to $v_1+v_2+v_3=0$. Suppose for a contradiction that three nonzero vectors of one colour sum to zero.

\emph{The colour $U_i$, where $i=(p,a)$.} If all three $u$ rows are nonzero, their entries at $p$ form a forbidden triple of colour $a$ for $f$. If all three vanish, the three bits $y_i$ are all one. Since two zero rows force the third to be zero, exactly one vector has $u=0$. It also has $x=0$, so the other two vectors have the same $u,x$. Their $y$ arrays agree after $i$ and differ at $i$. This is impossible, since for fixed $u,x$ the rule for $U_i$ either forces $y_i=0$ or forces $y_i=y_j$ for a fixed $j>i$.

\emph{The colour $E_{\ell,a}$.} All three $u$ rows are nonzero. The least of their first nonzero positions must occur at least twice. If it occurs three times, the entries there contradict the sum-freeness of colour $a$ for $f$. Otherwise the positions are $p,p,p'$ with $p<p'$, all on $\ell$. The first two vectors have $x_{p'}=0$ by the choice of the last point on $\ell$, whereas the third has $x_{p'}\ne0$.

\emph{The colour $X_j$, where $j=(q,b)$.} Unless $X_j$ is used early, $f(x_q)=b$. This cannot hold for all three vectors, so at least one use is early and $b\le g$. Three early uses would give $y_j=1$ for all three vectors. Exactly two early uses would put the remaining $x_q$ in $\ker\pi_b$, contrary to~\eqref{eq:projection}.

The unique early vector has its first nonzero $u$ entry at or after $q$. Each of the other two vectors either has $u=0$ or has its first nonzero $u$ entry strictly before $q$. They cannot both have $u=0$. To cancel before $q$, they must therefore have the same first nonzero position $p<q$ and the same entry $u_p$. In particular they have the same $a=f(u_p)$ and the same $i=(p,a)$.

For both vectors the line through $p$ in direction $\pi_a(x_p)$ contains $q$. Since $p\ne q$, their values of $\pi_a(x_p)$ agree. Also, each has $y_i+y_j=1$ in $\F_2$. On their sum, the early vector, we therefore have $\pi_a(x_p)=0$ and $y_i=y_j=1$. Thus $i$ satisfies~\eqref{eq:first} and precedes $j$, contradicting the choice of $j$.
\end{proof}

\section{Iteration}
\label{sec:iterate}

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
Lemma~\ref{lem:step} gives
\[
\frac{m'}{g'}=\frac m g+\frac12,\qquad \frac{k'}{g'}=\frac k g+\frac1{2^{s+1}}.
\]
At each step the first ratio increases by $1/2$. By taking $s$ large enough we can keep the second ratio close to one throughout the construction.

Fix a positive integer $R$ and put $s=\lceil 2\log R\rceil$. Starting with $m=k=g=r=1$ and the identity projection, apply Lemma~\ref{lem:step} $R$ times with this same $s$. Write $m_R,k_R,g_R$ for the final parameters. We obtain
\[
\frac{m_R}{g_R}=1+\frac R2,\qquad \frac{k_R}{g_R}=1+\frac R{2^{s+1}}\le1+\frac1{2R},\qquad \frac{m_R}{k_R}\ge\frac R2.
\]
The parameter $r$ takes the successive values $1,\ldots,R$, so
\[
g_R=\prod_{r=1}^R 2^{1+2(r+s)}=2^{R(R+2+2s)}.
\]
It follows that $\log m_R=R^2+O(R\log R)$.

For large $n$, choose $R$ maximal with $Rm_R\le n$. The factor $R$ ensures that we can fit at least $R$ whole blocks of length $m_R$ into a vector of length $n$. Then
\[
R^2\le\log n<\log\big((R+1)m_{R+1}\big)=R^2+O(R\log R),
\]
so $R\sim\sqrt{\log n}$.

Split a vector of length $n$ into blocks of length $m_R$, padding the last block with zeros if necessary. Use the position of the first nonzero block together with its colour in the construction above. Three vectors of one colour summing to zero would give a monochromatic zero-sum triple in this block. Since $n\ge Rm_R$, we obtain
\[
\chi_2(n)\le\left\lceil\frac n{m_R}\right\rceil k_R\le\left(1+\frac1R\right)\frac{2n}{R}=(2+o(1))\frac n{\sqrt{\log n}}.\qedhere
\]
\end{proof}

Keeping track of the error gives a slightly more precise form of Theorem~\ref{thm:schur}. Since $s=\lceil2\log R\rceil$,
\[
\log(Rm_R)=R^2+4R\log R+O(R).
\]
By the maximality of $R$, we have $\sqrt{\log n}\le R+2\log R+O(1)\le R+\log\log n+O(1)$. The block construction gives $n/\chi_2(n)\ge R^2/(2R+2)\ge(R-1)/2$. In the proof of Theorem~\ref{thm:schur} we have $m=\lfloor k/\log k\rfloor$ and $ht/k\ge1-2/\log k$. Applying the last estimate with $n=m$ and using $\sqrt{\log m}=\sqrt{\log k}+o(1)$, we obtain
\[
\frac{\log\Sm(k)}k\ge\frac{\sqrt{\log k}-\log\log k}{2}-O(1).
\]

It would be interesting to determine whether $\chi_2(n)\ll n/\log n$. This would match the lower bound of Bishnoi, Cames van Batenburg and Ravi~\cite{bishnoi} up to a constant factor and, by Lemma~\ref{lem:transfer}, would imply $S(k)\ge k^{ck}$ for some $c>0$ and all sufficiently large $k$.

\end{document}